\documentclass[11pt]{article}
\usepackage[letterpaper,left=1.08in,right=1.08in,top=1.01in,bottom=1.08in,headheight=15pt]{geometry}
\usepackage{amsmath,amsthm,amssymb,booktabs,xcolor,fancyhdr}
\usepackage[protrusion=true,expansion=false]{microtype}
\definecolor{ink}{RGB}{21,49,72}
\definecolor{link}{RGB}{6,89,100}
\usepackage[colorlinks=true,urlcolor=link,citecolor=link,linkcolor=link,
pdftitle={Near-Quadratic Gate and Near-Cubic Wire Lower Bounds for Depth-Two Modulo-Six Circuits},
pdfauthor={Xidan Song},pdfsubject={Computational complexity, modular circuits},
pdfkeywords={circuit lower bounds, modular gates, Walsh coefficients, arbitrary accepting sets}]{hyperref}
\newtheorem{thm}{Theorem}
\newtheorem{lem}[thm]{Lemma}
\newtheorem{cor}[thm]{Corollary}
\newtheorem{prop}[thm]{Proposition}
\theoremstyle{definition}

\newcommand{\F}{\mathbb F}\newcommand{\Z}{\mathbb Z}
\newcommand{\Mod}{\mathrm{MOD}}
\newcommand{\supp}{\mathrm{supp}}

\DeclareMathOperator{\dist}{dist}

\title{Near-Quadratic Gate and Near-Cubic Wire Lower Bounds for Depth-Two Modulo-Six Circuits}
\author{Xidan Song}
\date{28 December 2026}
\begin{document}
\thispagestyle{plain}
\begin{center}
{\Large\bfseries\color{ink}Near-Quadratic Gate and Near-Cubic Wire Lower Bounds\\[3pt]
for Depth-Two Modulo-Six Circuits\par}
\vspace{7pt}
{\large Xidan Song\par}
\vspace{3pt}
School of Computer Science, Wuhan University\\
{\small\href{mailto:liuqingdamafen@whu.edu.cn}{\texttt{liuqingdamafen@whu.edu.cn}}\quad
\href{https://orcid.org/0000-0003-2612-6296}{ORCID 0000-0003-2612-6296}}\\[5pt]
{\small 28 December 2026\quad$\cdot$\quad
\href{https://doi.org/10.5281/zenodo.25721206}{doi.org/10.5281/zenodo.25721206}}
\end{center}

\begin{abstract}
We prove that a depth-two modulo-six circuit computing any nonconstant Boolean test of Hamming weight modulo a fixed integer $d$ coprime to six requires $\Omega_d(n^2/\log^4 n)$ bottom gates and $\Omega_d(n^3/\log^4 n)$ input wires. The top accepting set is arbitrary, and each bottom gate may be an integer-valued table of an affine form modulo six. We single out one input and change a Boolean record while preserving a ternary Walsh coefficient to which few tables contribute. This bounds the number of incident tables from below at every input of a polynomial-size circuit. For $d=5$ we also prove simultaneous Hamming-distance bounds for the parity rows of the circuit. Size is superpolynomial if these rows admit a cover by $o((\log n)^2)$ groups, each within Hamming distance $e$ of an $r$-dimensional subspace on at least $n/4$ columns, where $(r+1)(e+1)\le n^{1-\beta}$ for fixed $\beta>0$.
\end{abstract}
\noindent{\small\textbf{MSC 2020}\enspace 68Q06\qquad\textbf{Keywords}\enspace Modular circuits, wire complexity, Walsh coefficients.}

\section{Introduction}\label{intro}
A modulo-six gate can couple two residue tests. For example, acceptance on $\{0,1,2\}$ is the exclusive-or of the parity of the input sum and a test of its residue modulo three. We exploit this coupling by changing the Hamming weight twice, preserving a different record at each step.

\paragraph{Model.}
Write $\Z_d=\Z/d\Z$ and $[P]$ for the indicator of a predicate. Let $x\in\{0,1\}^n$ and put
\begin{equation}\label{model}
 U(x)=c+\sum_{j=1}^s T_j(w_j\cdot x\bmod 6),\qquad
 [U(x)\bmod 6\in A]=R(|x|\bmod d).
\end{equation}
Here $A\subseteq\Z_6$ is arbitrary, $c$ is an integer, $w_j\in\Z_6^n$, and $T_j:\Z_6\to\Z$ absorbs any affine offset and output weight. The equality holds at every input. The profile $R:\Z_d\to\{0,1\}$ is nonconstant. The standard $\Mod_5$ target has $d=5$ and $R(t)=[t=0]$. An ordinary gate uses $T_j(t)=[t=0]$. Bottom accepting sets are unrestricted.

We count bottom tables with repetition. The number of input wires is at least $I=\sum_j|\{i:w_{j,i}\ne0\text{ in }\Z_6\}|$, counting a repeated input to one table just once. All logarithms are to base two. Write $L=\log n$ and $D=\log(2ns)$. All bounds are for sufficiently large $n$.

\begin{thm}[Gate and wire bounds]\label{gates}
For each fixed integer $d\ge2$ with $\gcd(d,6)=1$, every circuit satisfying \eqref{model} has
\[
                 s=\Omega_d(n^2/L^4),\qquad I=\Omega_d(n^3/L^4).
\]
If $s\le n^K$ for fixed $K>0$, every input occurs with nonzero coefficient in $\Omega_{d,K}(n^2/L^4)$ bottom tables.
\end{thm}

\newpage
\paragraph{Proof idea.}
The proof of Theorem~\ref{gates} ends in Section~\ref{short} and is self-contained. For the gate and wire bounds we only need one control bit. Taking a difference in this bit eliminates tables that ignore the chosen input. The other variables are divided into blocks. A choice of which blocks to complement is called a selector. As a function of the selector, a bottom table modulo three has Walsh spectrum inside two Hamming balls of radius two. A nonzero coefficient involving the control bit and sufficiently many selector bits must come from the ball centered at the parity vector of a table incident to that input. We prove that each such frequency needs linearly many candidate tables. Counting the possible contributions of one table proves the result.

\paragraph{Background.}
Grolmusz and Tardos~\cite{gt} developed a random clustering method for modular circuits. Chattopadhyay, Goyal, Pudl\'ak and Th\'erien~\cite[Theorem~1]{cgpt} proved a linear gate lower bound for $\Mod_q$ in generalized $\mathrm{CC}[m]$ circuits of arbitrary depth when $\gcd(q,m)=1$. We restrict the depth to two and obtain both a gate and an input-incidence bound.

Tomar~\cite[Theorem~3.40 and Remark~3.4]{tomar} obtains exponential bounds for, among other cases, singleton top tests and suitable products of accepting sets in Chinese remainder coordinates and their complements. Both $\{0,1,2\}$ and its complement project onto both factors of $\Z_2\times\Z_3$ and have size three, so neither is a product. Tomar's cyclic-interval theorem~\cite[Theorem~3.44]{tomar} uses bottom modulus three. The preprint submitted by Tanaka~\cite[Theorems~1.2--1.3 and Section~1.1(c)]{tanaka} gives exponential lower bounds with arbitrary accepting sets under a prime-power bottom-modulus hypothesis. Here the bottom and top moduli are both six. Our unconditional estimates are polynomial. The superpolynomial conclusion below has a separate hypothesis on the parity rows.

\subsection{Structure at target modulus five}\label{structure}
The following matrix is defined for all $d$. Let $u_j=w_j\bmod2$ and $v_j=w_j\bmod3$. Include the row $u_j$ in the binary matrix $M_2$ if $T_j(t)\bmod3$ depends on the parity of $t$ for at least one fixed ternary residue, equivalently if $T_j(t)\not\equiv T_j(t+3)\pmod3$ for some $t$. This includes every ordinary gate. Repetitions count by index. The structural bounds below take $d=5$.

\begin{thm}[Odd coefficients]\label{odd}
If \eqref{model} holds with $d=5$ and $s\le n^K$ for fixed $K>0$, then, with at most ten exceptions, every input occurs with an odd coefficient in $\Omega_K(n^2/L^4)$ rows of $M_2$.
\end{thm}

We next allow different approximating subspaces on different column sets. Consider $g\ge1$ pairs $(X_i,V_i)$ with $X_i\subseteq[n]$, $|X_i|\ge n/4$, and $V_i\le\F_2^{X_i}$ of dimension $r_i$. For each $i$ let $e_i$ be a nonnegative integer and put
\[
 d_i(u)=\dist(u|_{X_i},V_i),\qquad
 N=\#\{j:u_j\text{ is included in }M_2,\ d_i(u_j)>e_i\text{ for every }i\},
\]
where distance is Hamming distance. Call the counted rows \emph{escaping rows}. We have a \emph{cover} precisely when $N=0$. The sets $X_i$ may overlap arbitrarily.

\begin{thm}[Four simultaneous distances]\label{four}
Assume \eqref{model} with $d=5$, $s\le n^K$ for fixed $K>0$ and $1\le g\le4$. No cover is assumed.
\begin{enumerate}
\item If $(r_i+1)(e_i+1)\le n^{1-\beta}$ for every $i$, with $0<\beta\le1$ fixed, then
\[
                          N=\Omega_{K,\beta}(n^2/L^4).
\]
\item For any fixed $0<\epsilon,\delta<1$ there exists $c=c(K,\epsilon,\delta)>0$ such that $N\ge n^{2-\epsilon}$ if each $(r_i+1)(e_i+1)\le cn$ and $e_i+1\le n^{1-\delta}$.
\end{enumerate}
\end{thm}

When $4\mid n$, partition the inputs into four quarters. For the four zero subspaces, part 1 forces $\Omega_K(n^2/L^4)$ rows with more than $n^{2/3}$ odd weights in \emph{each} quarter. Four separate estimates could have counted disjoint rows. Corollary~\ref{packing} also finds many disjoint linearly independent sets among the escaping rows. For this example take $e_i=\lfloor n^{2/3}\rfloor$ and $\beta=1/4$.

\begin{thm}[More approximations at a common scale]\label{family}
Assume \eqref{model} with $d=5$, $s\le n^K$ for fixed $K>0$ and, for fixed $0<\beta\le1$,
\[
 (1+\max_i r_i)(1+\max_i e_i)\le n^{1-\beta}.
\]
Put $B=(1+g/L)^2\log(g+1)$. If $B=o(L)$ then
\[
                  N\ \ge\ (n^2/L^4)\,2^{-O_{K,\beta}(B)} .
\]
In particular, any fixed number of such approximations leaves $\Omega_{K,\beta,g}(n^2/L^4)$ escaping rows. For $g=O(L)$ the loss beyond $n^2/L^4$ is at most a power of $L$.
\end{thm}

\begin{thm}[Compressing a cover]\label{compression}
Assume \eqref{model} with $d=5$ and a cover by $g=o(L^2)$ approximations with $(r_i+1)(e_i+1)\le n^{1-\beta}$ individually, for fixed $0<\beta\le1$. Then
\[
              \log s=\Omega_\beta\left(
                   \frac{L^2}{g/L+\log(g+1)}\right).
\]
In particular $s$ is superpolynomial. The hypothesis on the product uses each group's own rank and error.
\end{thm}

\paragraph{Organization.}
Section~\ref{transfersec} reduces arbitrary accepting sets to a single coupled test. Section~\ref{short} proves Theorem~\ref{gates}. Section~\ref{fixed} uses three control bits for the odd coefficients. Sections~\ref{move}--\ref{application} develop the larger control records needed for simultaneous distances. Section~\ref{compresssec} treats covers directly. The appendices study the freedom to choose signs in the ternary records. They are independent of the proofs of the circuit bounds.

\section{Weight classes and the top predicate}\label{transfersec}
Write $a=U\bmod2$ and $b=U\bmod3$. We need to preserve many evaluations of one residue while varying a weight. Compare the transfer of vanishing for periodic pieces in Tomar~\cite[Lemma~3.42]{tomar}. For the two alphabets used here a contraction argument gives the following estimate on the whole cube.

\subsection{A transfer estimate}

In characteristic two take labels from $\mu_3$, the cube roots of unity, and in characteristic three from $\mu_2=\{1,-1\}$, using extension fields when needed. Write $\chi_z(x)=\prod_i z_i^{x_i}$. A list represents a function as a sum of terms $\chi_z P_z$, with each $P_z$ a multilinear polynomial. Its cost is $\sum_z 2^{\deg P_z}$, omitting zero terms. Repetitions are allowed. Products of lists cost at most the product of the costs after multilinearization. Fixed bit flips and restrictions do not increase cost.

\begin{lem}\label{transfer}
Suppose a nonzero function on $m$ bits has a list of cost $S$ with labels in $\mu_l$, where $l=2$ or $3$ as above. For fixed $d\ge2$ coprime to six, if it vanishes on a weight class modulo $d$, then $m=O_d(\log(2S))$. For labels from any fixed alphabet of $l$ nonzero field elements, a nonzero function of cost $S$ is nonzero on at least a fraction $2^{-O_l(\log(2S))}$ of the cube.
\end{lem}
\begin{proof}
Call a coordinate factored if the slice at one equals $z$ times the slice at zero for some allowed $z$. On an unfactored coordinate apply the contraction $F_1-z F_0$ with the label $z$ carrying the greatest total cost there. The result is nonzero. Matching terms lose at least one degree or vanish, since their new coefficient is $z(P_1-P_0)$. Other terms do not increase in degree. Thus the cost decreases by a factor at most $1-1/(2l)$. Within $O_l(\log(2S))$ steps all remaining coordinates are factored, so the result is a nonzero pure tensor $\lambda\chi_z$, with $\lambda\ne0$. Each assignment to the remaining coordinates has a nonzero completion, proving the support claim.

Let $\xi$ have order $d$ in an extension of the coefficient field. If residue $r$ is missing, the identity
\[
             F+\sum_{j=1}^{d-1} \xi^{-rj}\xi^{j|x|} F=0
\]
follows by summing the geometric progression. Apply the first contractions to the entire identity. The first term becomes pure after at most $4\log S+1$ steps for $l\le3$. The other lists cost at most $(d-1)S$ in total and their labels lie in the $d-1$ cosets $\xi^j\mu_l$ disjoint from $\mu_l$ by coprimality. The earlier contractions cannot increase their cost. Each surviving coefficient is still multilinear in the remaining bits. Now choose a heaviest competing label on each remaining coordinate. These contractions preserve the nonzero pure tensor and shrink the competing cost by a factor at most $1-1/(6(d-1))$. Within $5(d-1)\log((d-1)S)+1$ more steps all competitors would be gone. The identity rules this out if there are enough coordinates, giving the stated budget.
\end{proof}

For any fixed $t\in\Z_3$, the table modulo two is affine in the parity argument. In characteristic two, Fourier expansion in the ternary input gives three cube-root characters per row, each with an affine multiplier in the bits. Thus $a$ has cost at most $1+6s$. In characteristic three, interpolation gives
\begin{equation}\label{inter}
 b(x)=c+\sum_j\left(P_j(v_j\cdot x)+(-1)^{u_j\cdot x}Q_j(v_j\cdot x)\right),
 \qquad \deg P_j,\deg Q_j\le2.
\end{equation}
Here $P_j$ and $Q_j$ interpolate half the sum and half the difference of the two parity slices, respectively. In particular $Q_j$ is nonzero precisely for indices included in $M_2$. Consequently $b$ has cost at most $1+8s$ and $h=[b\ne1]=(b-1)^2$ has cost at most $(2+8s)^2$. A specified record of $M$ Boolean evaluations of $a$ or $h$, each obtained by restrictions and fixed flips, has indicator of cost at most $(1+(2+8s)^2)^M$ in its own field.

\begin{cor}[A nearby nonzero point]\label{near}
If a nonzero list function has cost $S$, some nonzero point is within Hamming distance $O(\log(2S))$ of any prescribed vertex, for either alphabet above.
\end{cor}
\begin{proof}
Choose a closest nonzero point. Fix all coordinates where the two vertices agree. The restricted function is supported at the chosen point alone, since every other vertex of this subcube is closer. Apply the support conclusion of Lemma~\ref{transfer}.
\end{proof}

Two cost details will be used repeatedly. If every physical bit is a constant, a new variable or its complement, variables may occur many times and the bounds still hold. Substitution collects the weights of each variable into a new linear form with offset. Also a system of $R_0$ binary affine equations has indicator of cost at most $2^{R_0}$ in either field. In characteristic two each factor is affine. In characteristic three each uses at most two sign characters. Joint tests multiply their costs.

\subsection{Reducing the top accepting set}
For each $t\in\Z_3$, look at the two values of the accepting predicate on the column with $b=t$, ordered by $a=0,1$. There are four possibilities, the constants zero and one and the two literals $a$ and $1-a$.

\begin{lem}[Normalization]\label{normal}
Under \eqref{model} with $d$ fixed and coprime to six, either $\log(2s)=\Omega_d(n)$ or we can change only $c$ and replace $A$ by $\{0,1,2\}$ while preserving the output on all inputs. In the latter case, using $a,b$ for the shifted residues and putting $h=[b\ne1]$, we have
\begin{equation}\label{exact}
 [U\bmod6\in\{0,1,2\}]=a\oplus h=R(|x|\bmod d).
\end{equation}
\end{lem}
\begin{proof}
If the column $b=t$ is constant with value $\epsilon$, its indicator $1-(b-t)^2$ over $\F_3$ vanishes on a weight class with $R=1-\epsilon$. Its cost is at most $1+(2+8s)^2$. Lemma~\ref{transfer} gives the exponential alternative unless that column is never reached. Discard every such unreachable column. At least one column remains. If all remaining columns have the same literal, the output is $a$ or $1-a$, a nonzero function of cost at most $2+6s$ vanishing on a weight class. The lemma again gives the exponential alternative.

Otherwise fill discarded columns with arbitrary literals. The completed table is $a\oplus\phi(b)$ for a nonconstant Boolean function on three residues. Write $\phi(b)=\epsilon\oplus[b\ne t]$, with $t$ the exceptional argument. Add to $c$ the residue $\kappa$ specified by $\kappa\equiv\epsilon\bmod2$ and $\kappa\equiv 1-t\bmod3$. The new expression is exactly \eqref{exact}, as is seen by checking the six residues.
\end{proof}

Normalization leaves every weight, table and row index unchanged. Hence it preserves $I$, $M_2$ and all approximation data. It applies throughout the polynomial-size arguments. In Theorem~\ref{compression} the exponential alternative already implies the claim.

\section{Changing the record on fixed blocks}\label{short}
We first give the argument with a single distinguished input. We formulate the two changes of weight for a finite set of control assignments so that the same lemma can later be used for the structural bounds.

\subsection{Selectors and their spectra}
Fix some input positions as controls and use a set $Y$ of $q$ distinct control assignments. Write $S(y)\in\Z_d$ for the weight of assignment $y$, up to an additive constant. On the remaining positions take disjoint blocks $B_0,B_1,\ldots,B_k$. Hold any positions outside the controls and these blocks fixed. A base $x$ specifies bits in the blocks. For $\sigma\in\F_2^k$ complement every bit in $B_i$ when $\sigma_i=1$ for $i\ge1$. Denote the resulting block assignment by $x^\sigma$. The block $B_0$ never flips. For any function $f$ its \emph{record} is the array $(f(x^\sigma,y))_{\sigma,y}$. Put $M=2^k$. If $z_i$ is the base weight on $B_i$ modulo $d$, the target record is
\begin{equation}\label{target}
 G_z(\sigma,y)=R(c_\sigma+S(y)+\theta_\sigma\cdot z),\qquad
 \theta_\sigma=(1,(-1)^{\sigma_1},\ldots,(-1)^{\sigma_k}).
\end{equation}
Here $c_\sigma$ includes fixed bits and $\sum_{i\ge1}\sigma_i|B_i|$. We use $\theta_\sigma$ only for the signs in this weight formula.

For a ternary function of the selector we use the unnormalized Walsh coefficient $\sum_\sigma(-1)^{\nu\cdot\sigma}f(\sigma)$ at $\nu\in\F_2^k$. Inversion is valid since $2^k$ is invertible in $\F_3$. A polynomial of multilinear degree at most two in the selector has no coefficients above weight two, by writing each bit as $(1-(-1)^{\sigma_i})/2$. At each fixed $y$, the ternary input form in \eqref{inter} is affine in $\sigma$. The parity factor translates the Walsh spectrum by the center
\[
                 \gamma_j=\left(\sum_{\ell\in B_i}u_{j,\ell}\bmod2\right)_{1\le i\le k}.
\]
Thus the $P_j$ term has spectrum in the radius-two ball about zero, and the modulated $Q_j$ term in the radius-two ball about $\gamma_j$. These centers do not depend on $x$. If the controls are individual bits, the same observation applies on the combined cube. The unmodulated center stays zero and each $\gamma_j$ is extended by the parity coefficients on the controls.

\subsection{Two changes of weight}
Let $\Psi(x)$ be any function of the full ternary record of $b$ such that the records of a specified collection of bottom tables determine $\Psi(x)$ for all bases. This includes a selected Walsh coefficient to which only these tables can contribute.

\begin{lem}[Preserving a value]\label{toggle}
There are constants $C_d$ sufficiently large and $c_d>0$ sufficiently small with the following property. Suppose $|B_i|\ge C_d qMD$ for all $0\le i\le k$, $|B_0|\ge n/9$ and the specified collection has at most $c_dn$ tables. At any attained value of $\Psi$, the set of possible $h$ records is invariant under translation over $\F_2$ by the span of
\[
                   G_z+G_{z+e_0},\qquad z\in\Z_d^{k+1},
\]
where $e_0$ increments the unflipped weight. For $d=5$ this span contains every array $[S(y)\in E_\sigma]$ with the $E_\sigma$ chosen independently among even subsets of $\F_5$. For any admissible $d$, when $Y=\{0,1\}$ and $S(y)=y$, the span is the entire binary record space.
\end{lem}
\begin{proof}
Start from any realization at the prescribed value.
First keep the entire $b$ record fixed, including its signs after subtracting one. The product of the tests $1-(b-b_{\rm old})^2$ on all $qM$ evaluations is nonzero at the current base and has log cost $O(qMD)$ over $\F_3$. Vary only one block. By Lemma~\ref{transfer} this indicator cannot vanish on any weight class there. Prescribe its weight residue and repeat for each block. This attains arbitrary $z$ with the original $h$ and $\Psi$.

Next hold the entire $a$ record fixed while changing only $B_0$. Require also that each specified table's linear input on $B_0$ keep its current residue modulo six. Over characteristic two, equality modulo two uses an affine test, and equality modulo three uses a sum of three cube-root characters. The combined indicator is nonzero at the current realization and has log cost $O(qMD+c_dn)$. Increase $C_d$ and decrease $c_d$ so that Lemma~\ref{transfer} allows the increment $z_0\mapsto z_0+1$. As $B_0$ never flips, the constraints preserve the specified tables simultaneously at every $(\sigma,y)$. Thus $\Psi$ has the same value at the endpoint. By \eqref{exact}, the change in the $h$ record is exactly $G_z+G_{z+e_0}$. Iteration gives the span. The second step uses constraints on up to $c_dn$ tables only on the large unflipped block.

For the span calculation, take a primitive $d$th root $\xi$ in an extension of $\F_2$. Since $d$ is odd, Fourier inversion on $\Z_d$ holds there. Write $R(t)=\sum_j\alpha_j\xi^{jt}$. Let a binary functional $(\lambda_{\sigma,y})$ annihilate every generator. For any $j\ne0$ with $\alpha_j\ne0$, the frequency $j \theta_\sigma$ in the variable $z$ determines both $j$ and $\sigma$. The leading entry gives $j$ and $j\ne-j$ in $\Z_d$. Its coefficient gives
\[
          0=\alpha_j(1+\xi^j)\xi^{jc_\sigma}
                  \sum_y \lambda_{\sigma,y}\xi^{jS(y)} .
\]
At least one such $j$ exists. For a single bit this forces $\lambda_{\sigma,0}=\lambda_{\sigma,1}=0$ because $\xi^j\ne0,1$ and the coefficients are binary.

For $d=5$, first use the five formal residues as $Y$ with $S(y)=y$. Squaring shows that $\alpha_{2j}=\alpha_j^2$ and multiplication by two permutes the four nonzero modes transitively. All four coefficients are therefore nonzero. By inversion, the annihilator is constant on the five residues at each selector. Conversely these constants annihilate the generators by translation of the summation variable. This gives precisely the even masks independently at each selector. Pulling back along $S$ proves the assertion for arbitrary controls.
\end{proof}

\subsection{One input gives the gate and wire bounds}
\begin{proof}[Proof of Theorem~\ref{gates}]
First assume $s\le n^K$ and normalize by Lemma~\ref{normal}. Choose any input $i$ as the single control $y$. Set
\[
 k=\left\lfloor\log\frac{n}{C DL}\right\rfloor,\qquad M=2^k,
\]
where $C$ is sufficiently large in terms of $d$. Take $|B_0|=\lfloor n/8\rfloor$ and $k$ disjoint further blocks of size $\lfloor n/(4(k+1))\rfloor$, avoiding $i$. Fix the unused inputs to zero. Since $k\le L$ and $MD\le n/(CL)$, these blocks meet the size requirements of Lemma~\ref{toggle} for $q=2$.

For each $\nu\in\F_2^k$ with $|\nu|\ge2$, consider
\[
      \Psi_\nu(x)=\sum_{\sigma,y}(-1)^{\nu\cdot\sigma+y}
                               (b(x^\sigma,y)-1)\quad\text{in }\F_3 .
\]
Only tables with $Q_j\ne0$, $w_{j,i}\ne0$ and $\dist(\gamma_j,\nu)\le2$ can contribute. Indeed the combined frequency $(\nu,1)$ has weight at least three. This eliminates every unmodulated term, and tables ignoring $i$ cancel in the sum over $y$. The radius bound gives the last condition. Hence these candidate tables determine $\Psi_\nu$.

If there were at most $c_dn$ candidates, Lemma~\ref{toggle} would realize every $h$ record at a single fixed value of $\Psi_\nu$. For the zero record $b-1$ vanishes everywhere. For a record supported at one point $b-1$ is a signed point mass and every Walsh coefficient is nonzero. This is impossible. In applying the lemma one frequency at a time, we use the same blocks for all frequencies.

Let $V_k=1+k+\binom{k}{2}$. A table is counted for at most $V_k$ frequencies, so the number of tables incident to $i$ is at least
\[
             \frac{c_dn(M-k-1)}{V_k}
             =\Omega_d\left(\frac{n^2}{D L^3}\right)
             =\Omega_{d,K}(n^2/L^4).
\]
For the unconditional bounds first absorb tables with $w_j=0$ into $c$. If more than $n^3$ tables remain, both claims follow immediately since each remaining table uses an input. Otherwise apply the preceding result with $K=3$ and sum over the $n$ inputs for the incidence bound. Removing the zero rows did not change $I$.
\end{proof}

\section{Odd coefficients and common control assignments}\label{fixed}
From here on $d=5$. We work after Lemma~\ref{normal}, so \eqref{exact} holds. For estimates with $s$ unrestricted in Theorem~\ref{compression}, the other case of that lemma has already been disposed of. Our next goal is to find tables incident to an input with \emph{odd} coefficient. For this we use a record on three input bits. We first show how to realize a given control record at all selectors on a suitable choice of blocks.

\begin{lem}[Common blocks]\label{common}
Use at most $n/2$ physical positions as controls and fix $q$ distinct assignments on them. Suppose some assignment of the free bits realizes the control record $h_0(y)$. For sufficiently large absolute $C$ and $qDL\le c n$ with $c$ sufficiently small, put
\[
          k=\lfloor\log(n/(CqDL))\rfloor,\qquad M=2^k .
\]
One can take any prescribed $\lfloor n/8\rfloor$ free positions as $B_0$, choose disjoint further blocks $B_1,\ldots,B_k$ among the other free positions, and fix the free positions outside these $k+1$ blocks so that Lemma~\ref{toggle} applies and some base satisfies $h(x^\sigma,y)=h_0(y)$ for every $\sigma,y$.
\end{lem}
\begin{proof}
The set of free assignments realizing $h_0$ has density at least $2^{-O(qD)}$ by the support bound of Lemma~\ref{transfer} applied to its indicator. Reserve $B_0$ and take $k$ disjoint pools of size $a_0=\lfloor n/(4(k+1))\rfloor$ elsewhere. In each pool successively choose two assignments at distance at least $a_0/16$. Replace the current set by the intersection of their sections on the remaining positions.

If the current density is $\delta$, two uniform independent pool assignments have expected intersection density at least $\delta^2$ by averaging the squared conditional densities. The probability of distance less than $a_0/16$ is at most $2^{-a_0/2}$ by the binomial bound $\sum_{j\le a_0/16}\binom{a_0}{j}\le 2^{a_0/2}$. Thus one can keep density at least $\delta^2/2$ whenever $2^{-a_0/2}\le\delta^2/2$. This holds throughout by induction. Indeed $1+\log(1/\delta)$ at most doubles at each successful step and is bounded by $O(MqD)=O(n/(CL))$, whereas $a_0=\Omega(n/L)$. Take $C$ large and then $c$ small.

Choose a common completion in the final intersection. The difference supports of the pairs are the $B_i$ for $i\ge1$, and either member of each pair is obtained from the first by the associated flip. The construction works for all $2^k$ choices. Freeze only the free positions outside $B_0,\ldots,B_k$. In later transfers the bits inside all these blocks, including $B_0$, can vary. Each flip block has size at least $a_0/16$, large enough for Lemma~\ref{toggle}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{odd}]
Choose any eleven input positions. Temporarily set all other bits to zero. Color each chosen vertex $i$ by $h(e_i)$, where $e_i$ is the unit input. At least six have one color. Color their edges $ij$ by $h(e_i+e_j)$. A two-coloring of $K_6$ contains a monochromatic triangle. Indeed one vertex has three neighbors in one color, and either two of them share an edge of that color or the three form a triangle in the other color. On the three selected variables the initial record $h_0(y)$ depends only on $|y|$. For weights zero and three this is automatic.

Take these three positions alone as controls, with $q=8$ and $S(y)=|y|$. The other $n-3$ bits are free. Lemma~\ref{common} makes this symmetric record simultaneous at all selectors. Since $S$ never takes the value four, any subset of $\{0,1,2,3\}$ extends to an even mask by possibly adjoining four. Thus the translations in Lemma~\ref{toggle} can change this record to zero everywhere, or to the indicator of just $(\sigma,y)=(0,0)$.

For any $\nu$ consider the ternary coefficient at $(\nu,1,1,1)$ of $b-1$. Only rows of $M_2$ with $\dist(\gamma_j,\nu)\le2$ and at least one odd coefficient on the three controls can contribute. Without an odd control coefficient the dependence on the three bits has degree at most two. If there were at most $c_5 n$ candidates, both records above would occur at the same coefficient value, a contradiction. Counting over all $M$ frequencies as in Theorem~\ref{gates}, the eleven positions meet $\Omega_K(n^2/L^4)$ distinct row indices of $M_2$ in an odd coefficient. Take the eleven positions with the smallest odd degrees. Their degree sum is at most eleven times the eleventh smallest degree, proving the assertion.
\end{proof}

\section{Moving the flip blocks}\label{move}
For the subspace estimates we must arrange the blocks subject to parity constraints. In this section all $n$ bits can vary. We use a different number $m$ of selector bits and put $M=2^m$. The argument below only involves modulus five.

For $m$ selector bits $\sigma$ use the labels $0,1,\ldots,m$. The unflipped label is $0$, with $\sigma_0=0$. A plan assigns a label $\ell_j$ to each coordinate and evaluates the record at
\[
                       x_j^\sigma=x_j\oplus\sigma_{\ell_j}.
\]
Some labels of coordinates may be fixed. On the remaining coordinates specify allowed labels separately at each position. A plan must also satisfy $R_0$ binary affine equations in the indicators $[\ell_j=i]$, independent of the base bits $x$. Assume at least one plan is feasible. For a label $i$ write $A_i$ for all positions allowing that label. A fixed position allows exactly its prescribed label. All base bits may vary.

\begin{lem}[Moving one label]\label{one}
Write $M=2^m$. From any feasible plan and base, choose one component $f=a$ or $h$ and one label $i$. There is a feasible plan with the same base, the same complete weight record modulo five and the same $f$ record such that all but
\[
                       O(MD+R_0+m+1)
\]
positions in $A_i$ have label $i$. The additive $R_0$ can be replaced by the rank of the equations restricted to the replacement variables in this proof.
\end{lem}
\begin{proof}
Group the positions of $A_i$ by their old label and their base bit. In each class partition into batches of five, with at most four leftover positions. Keep the leftovers. In each full batch use one Boolean variable, where zero replaces the whole batch by label $i$ and one keeps all old labels. Every weight residue is preserved for every setting of these variables, since a changed batch contributes either zero or five ones to each selector. The old plan is the all-ones setting.

At any fixed selector each input position is a literal or constant on these variables. In the field appropriate to $f$, test equality of its entire record to the old one and multiply by the feasibility indicator. This is nonzero at the old plan and has log cost $O(MD+R_0)$. All label indicators are affine on these choices. Redundant consistent equations can be dropped. Apply Corollary~\ref{near} at the all-zero setting. At most $O(MD+R_0)$ batches need keep their old labels. There are at most $8(m+1)$ leftovers.
\end{proof}

\begin{thm}[Realization over admissible plans]\label{records}
For each label $i$, let $\rho_i$ be a uniform upper bound on the rank of the equations in the batch variables of Lemma~\ref{one} over all feasible starting plans, bases and batch choices for that label. We may always take $\rho_i=R_0$. For an absolute $C$ suppose each label $i$, including zero, satisfies one of these conditions.
\begin{enumerate}
\item At least $CMD$ coordinates are fixed at label $i$.
\item $|A_i|\ge C(MD+\rho_i)$.
\end{enumerate}
Under \eqref{exact}, for any vector $z=(z_0,\ldots,z_m)\in\F_5^{m+1}$ every Boolean record on $\F_2^m$ is attainable for $h$, and separately for $a$, with the weight record
\begin{equation}\label{eta}
                 \eta_z(\sigma)=z_0+\sum_{i=1}^m(-1)^{\sigma_i}z_i .
\end{equation}
The plan and base may depend on the requested component, record and $z$.
\end{thm}
\begin{proof}
Every actual weight record has form \eqref{eta}. A position of positive label $i$ contributes $1/2+(x_j-1/2)(-1)^{\sigma_i}$ over $\F_5$, and an unflipped position contributes $x_j$. These sign characters are independent by Walsh inversion. Changing the number of base ones at a fixed label changes exactly the corresponding $z_i$ by the same increment.

Starting from a realized $f$ record, bring at least a sufficiently large constant times $MD$ coordinates to the desired label. This follows from the first condition directly or from Lemma~\ref{one} under the second, since $m+1\le M$. Hold the plan and all other base positions fixed. On these coordinates the indicator of the chosen record is nonzero and has log cost $O(MD)$. Lemma~\ref{transfer} allows the base weight at this label to take every residue while retaining $f$. No equation on labels is affected. Apply this successively to each label. The sets $\mathcal A,\mathcal H$ of attainable records for $a,h$ over all plans are thus separately independent of $z$. The weight-preserving step uses the full weight \emph{record}, even when the cardinalities of the individual blocks change.

By \eqref{exact}, $\mathcal H=\mathcal A+G_z$ with $G_z(\sigma)=R(\eta_z(\sigma))$ for every $z$. Hence both sets are invariant under the span of the differences $G_z+G_0$ over $\F_2$. To show this span is full, suppose $\sum_\sigma c_\sigma G_z(\sigma)$ is constant in $z$. Take a primitive fifth root $\xi$ in characteristic two. Choose any nonzero mode $j$ of $R$ with nonzero Fourier coefficient. At frequency $j(1,(-1)^{\sigma_1},\dots,(-1)^{\sigma_m})$ only the term indexed by $\sigma$ contributes, since the first entry determines $j$ and the remaining entries determine the signs. Thus $c_\sigma=0$ for all $\sigma$. Nonempty translation-invariant sets for the whole binary space are the whole space.
\end{proof}

\section{Signed lifts of records on four groups}\label{sec:faces}
The three-bit argument used a missing weight residue to change one record to zero. When every residue occurs, even masks need not allow that change. The following construction uses a quotient of a space of functions on the controls. The quotient discards functions of low degree on a control group.

Let $y=(y_1,\ldots,y_g)$ be control groups, each with increment $s_i(y_i)\in\F_5$, and put $S=\sum_i s_i(y_i)$. Write $\sigma\in\F_2^m$ for an external selector, $M=2^m$, and $\chi_\nu(\sigma)=(-1)^{\nu\cdot\sigma}$. Given a Boolean record $h_0(y)$ and arbitrary even subsets $E_\sigma\subseteq\F_5$, consider ternary lifts
\begin{equation}\label{eq:faceslift}
 B_\sigma(y)^2=h_0(y)\oplus[S\in E_\sigma].
\end{equation}
The right side is read as a bit in $\F_3$. We study the unnormalized coefficients $\widehat B_\nu(y)=\sum_\sigma\chi_\nu(\sigma) B_\sigma(y)$. A function \emph{missing a group} is independent of at least one group. Write $\mathcal U$ for the span of such functions. All linear contrasts killing these functions vanish on $\mathcal U$. The signs in \eqref{eq:faceslift} are initially unconstrained. Obstructions in this model do not assert that a small circuit produces the chosen signs.

\subsection{A record forcing nonconstant projected coefficients}

\begin{lem}[Direct sums on a control axis]\label{lem:axis}
Over an extension of $\F_3$ take a primitive fifth root $\xi$. On $m_i\ge5d_i-1$ bits $x_i$ let $V_i$ be the functions of multilinear degree less than $d_i$, where $d_i\ge1$. The five spaces
\[
             V_{i,t}=\xi^{t|x_i|}V_i,\qquad t\in\F_5
\]
form a direct sum. In particular, for $1\le g\le4$ no nonzero function supported on one residue of $\sum_i|x_i|\bmod5$ is a sum of terms each in $V_i$ in at least one group $i$ with arbitrary dependence on the other groups.
\end{lem}
\begin{proof}
Suppose $\sum_t \xi^{t|x_i|} P_t(x_i)=0$ with some $P_t\ne0$. Choose a highest-degree monomial $A$ in $P_t$ with nonzero coefficient. Outside $A$ assign $d_i$ separate positions to each of the four other modes $u$. On a position assigned to $u$ contract a function by its one-slice minus $\xi^u$ times its zero-slice. Each contraction reduces the polynomial degree of its assigned mode by at least one or kills the term, and does not raise any other degree. The coefficient of $A$ in the polynomial of mode $t$ is multiplied by $\xi^t-\xi^u\ne0$ since no larger monomial can contribute. Thus only mode $t$ survives and it is nonzero, a contradiction.

Extend the joint bases of the five spaces on each axis to a basis of its full function space. If $f$ is supported on residue $a$, then $f=\xi^{t(\sum_i|x_i|-a)} f$ for every $t$. Applying each modulation to its hypothesized sum shows that every tensor basis element occurring in $f$ must have some axis in $V_{i,t}$ for every $t$. One axis can account for at most one mode. Four axes cannot cover five modes.
\end{proof}

\begin{prop}[Incompatible common projections]\label{prop:facesall}
Take $g=4$ and $y_i=(x_i,c_i)$ with $x_i$ as in Lemma~\ref{lem:axis} and $c_i$ consisting of $d_i$ further bits. Use $s_i(y_i)=|x_i|\bmod5$ and $h_0(y)=\prod_{i,j} c_{i,j}$. Let $\mathcal L$ be the span of functions of degree less than $d_i$ in at least one group $(x_i,c_i)$. If the list of $E_\sigma$ contains the empty set and the five pairs $\{j,j+1\}$ for $j\in\F_5$, every lift in \eqref{eq:faceslift} has some $\widehat B_\nu\notin\mathcal L$ with $\nu\ne0$.
\end{prop}
\begin{proof}
Otherwise Walsh inversion gives $A_E=B_E-B_\varnothing\in\mathcal L$ for representatives of these sets. Fix $x$ and take the alternating sum on all auxiliary bits $c$. Every term in $\mathcal L$ is killed since it cannot involve all $d_i$ auxiliary bits in its deficient group. If $S\notin E$, both lifts vanish except possibly at $c=\mathbf1$, so $A_E(x,\mathbf1)=0$. If $S\in E$, then $B_E(x,\mathbf1)=0$. Consequently
\[
        A_E(x,\mathbf1)=-B_\varnothing(x,\mathbf1)[S\in E].
\]
The factor $B_\varnothing(x,\mathbf1)$ is everywhere a unit. The five pair indicators span all functions on $\F_5$ over $\F_3$, since a vector orthogonal to them alternates in sign around an odd cycle and hence vanishes. Taking linear combinations gives a nonzero single-residue function in the sum excluded by Lemma~\ref{lem:axis}.
\end{proof}

The restriction to four groups is sharp for this test. For $g\ge5$ put $P=\sum_{j=1}^4 j s_j(y_j)$ and $H(t)=1+[t=0]$ over $\F_3$. The lift $B_\sigma=H(P)([S\in E_\sigma]-h_0)$ works for every record with $\widehat B_\nu\in\mathcal U$ for every $\nu\ne0$. In fact $H$ has zero sum and its Fourier frequencies on $\F_5$ are nonzero. A frequency of $H(P)F(S)$ in the group increments has form $\alpha(1,2,3,4,0,\ldots)+\beta\mathbf1$ with $\alpha\ne0$ and has a zero coordinate. This expansion over an extension descends to $\F_3$ by applying any $\F_3$-linear projection fixing $1$.

\section{Preserving a quotient coefficient during transfer}\label{sec:preserve}

A circuit provides more than the pointwise existence of signed lifts. For a suitable frequency a transfer of the Boolean record can retain its \emph{actual} ternary coefficient in a quotient. The argument below uses a separate transfer for each frequency, always beginning at the same realization.

Use at most $n/2$ control bits, with $q$ designated distinct assignments indexed by a set $Y$. Write $x$ for the remaining free bits and $S(y)\in\F_5$ for the control weight modulo five, up to a common offset. Let $\mathcal L\subseteq\F_3^Y$ be a linear space containing the constants, and let $\pi$ be projection onto $Q=\F_3^Y/\mathcal L$. A table is active if $\pi T_j(x,\cdot)$ is nonzero for some $x$, reading the table modulo three at its specified affine input. Suppose some free input realizes $h(x,\cdot)=h_0$. For each of the sixteen even sets $E\subseteq\F_5$ define
\[
 h_E(y)=h_0(y)\oplus[S(y)\in E],\qquad
 U_E=\pi\{F\in\F_3^Y:\supp F\subseteq\supp h_E\},\qquad
 \mathcal J=\bigcap_E U_E.
\]
Let $\bar\pi$ denote projection all the way to $\bar Q=Q/\mathcal J$, with $r=\dim\bar Q\le q$.

\begin{prop}[Preservation and active tables]\label{prop:preserve}
Assume \eqref{exact} and suppose that for at least one even $E$ no function $B$ satisfying $B^2=h_E$ has $\pi B\in\mathcal J$. If $q^2 DL^3\le c n$ for a sufficiently small absolute constant $c>0$, the number of active tables is
\[
                \Omega\left(\frac{n^2}{q r D L^3}\right).
\]
If the unmodulated part $P_j$ of every active table in \eqref{inter}, evaluated at every free input, belongs to $\mathcal L$ as a function of the controls, it suffices that $qDL\le cn$.
\end{prop}

\begin{proof}
The hypothesis implies $r\ge1$ since every Boolean support has at least one lift, for example its indicator. No element of $\bar Q$ is the projection of a signed lift for all sixteen $E$. Indeed the projection for a given $E$ lies in $U_E/\mathcal J$ and the intersection of those spaces is zero. The zero element itself is excluded for at least one $E$ by hypothesis.

\paragraph{Fixed blocks and candidate tables.}
Use Lemma~\ref{common} with the given realization of $h_0$, and keep the resulting blocks for the entire proof. In particular, $M=2^k=\Theta(n/(qDL))$. For $|\nu|>2$ let $N_\nu$ count the active tables with $\dist(\gamma_j,\nu)\le2$. Under the additional hypothesis allow all $\nu$. Let $\mathcal C$ consist of the allowed frequencies with $N_\nu\le c_1n$ for a sufficiently small absolute $c_1>0$. For any base define
\[
 Q_\nu(x)=\pi\left(\sum_{\sigma} \chi_\nu(\sigma)(b(x^\sigma,\cdot)-1)\right).
\]
For $\nu\in\mathcal C$ the $N_\nu$ candidates determine $Q_\nu$ for every base. Indeed inactive tables vanish after projection, and the constant term vanishes since $\mathcal L$ contains constants. The unmodulated terms vanish by the weight restriction or the additional hypothesis. The radius-two bound of Section~\ref{short} accounts for all remaining terms.

\paragraph{One starting base for each list of masks.}
With no constraints on tables, Lemma~\ref{toggle} realizes the record $(h_{E_\sigma})_\sigma$ for any list of even masks, starting from the simultaneous $h_0$ record. Fix one base $x_*$ realizing this list and write $B_\sigma=b(x_*^\sigma,\cdot)-1$. For each $\nu\in\mathcal C$ separately apply Lemma~\ref{toggle} from this same $x_*$ with $\Psi=Q_\nu$. By toggling $E_\sigma\triangle E$ at each selector, reach the constant list with prescribed mask $E$. There every signed lift is supported on $\supp h_E$. Thus $Q_\nu(x_*)\in U_E$. The endpoint may depend on $\nu$ and $E$, whereas $x_*$ was fixed before choosing either. This proves $Q_\nu(x_*)\in\mathcal J$ simultaneously for all $\nu\in\mathcal C$. We never need two distinct coefficients to be preserved by one transfer.

\paragraph{Counting lists.}
Let $p$ be the number of frequencies outside $\mathcal C$. The set $\mathcal C$ depends only on the fixed blocks and the tables. It is independent of the chosen list. Every list has a realization for which the sequence $(\bar\pi B_\sigma)_\sigma$ has Walsh spectrum supported on the same $p$ frequencies, by the preceding argument. By Walsh inversion at most $3^{rp}$ sequences are possible. Each sequence is compatible with at most $15^M$ lists, since at every selector its value rules out at least one of the sixteen masks. Count lists of masks even if different masks give identical Boolean records. Thus
\[
                 16^M\le 3^{rp}15^M,\qquad
                 p\ge\frac{\log(16/15)}{\log 3}\frac Mr>\frac M{20r}.
\]
In the general case at most $1+k+\binom k2$ frequencies were excluded for small weight, which is at most $M/(40r)$ by $r\le q$ and $q^2DL^3\le cn$ for sufficiently small $c$. Under the additional assumption none were excluded. Thus at least $M/(40r)$ frequencies have more than $c_1 n$ candidates. Each active table is counted at most $1+k+\binom k2=O(L^2)$ times. Since $M=\Omega(n/(qDL))$, the asserted bound follows.
\end{proof}

\begin{cor}[Four-group control record]\label{cor:facesfour}
Use the groups, $\mathcal L$ and $h_0$ of Proposition~\ref{prop:facesall} as a realized control record in Proposition~\ref{prop:preserve}. Then $\mathcal J=0$, no lift of $h_\varnothing$ projects to zero, and the active-table bound applies.
\end{cor}
\begin{proof}
Every element of $\mathcal J$ belongs to $U_\varnothing$, so it has a representative $f(x)[c=\mathbf1]$, where here $x$ denotes the weight bits of the controls. For each even $E$, subtract a representative supported on $\supp h_E$ to obtain $D_E\in\mathcal L$. If $S\notin E$, $D_E$ vanishes off the core $c=\mathbf1$, so the alternating sum on the auxiliary bits gives $D_E(x,\mathbf1)=0$. If $S\in E$, then $D_E(x,\mathbf1)=f(x)$. Thus $f(x)[S\in E]$ lies in the sum of the low-degree spaces on the weight bits for all five cyclic pairs. The pair span and Lemma~\ref{lem:axis} imply $f=0$. Finally any lift of $h_\varnothing$ is supported on the core and nonzero there, so the same alternating sum shows that it cannot belong to $\mathcal L$.
\end{proof}

\section{From a control record to simultaneous distances}\label{application}
Use $m$ control axes. Throughout this section $T_i$ denotes a set of axes, distinct from the bottom tables in \eqref{model}. Axis $j$ is assigned a nonempty set $I_j$ of approximation indices. Define
\[
 Z_j=\bigcap_{i\in I_j}X_i,\qquad R_j=\sum_{i\in I_j}r_i,\qquad E_j=\max_{i\in I_j}e_i .
\]
Let $T_i=\{j:i\in I_j\}$ be nonempty for every $i$. We require that among any five distinct indices two of their $T_i$ intersect. This is automatic for at most four approximations.

\subsection{The role of the number five}
Use $d_j$ without an argument for an axis degree threshold, reserving $d_i(u)$ for distance. On axis $j$ take $5d_j-1$ weight bits and $d_j$ auxiliary bits, with $d_j\ge3$. Write $S$ for the total weight on weight bits modulo five. Let $h_0$ indicate that all auxiliary bits are one. Let $\mathcal L$ be spanned by functions which for some $i$ have degree less than $d_j$ on \emph{each} axis $j\in T_i$, separately, with arbitrary dependence on all other axes. Degrees include both types of bits. Write $\mathcal L_x$ for the corresponding space on weight bits only.

No nonzero function in $\mathcal L_x$ can be supported on a single residue of $S$. Use the bases of Lemma~\ref{lem:axis}. For a function supported on $S=a$, multiplication by $\xi^{t(S-a)}$ leaves the function fixed for every $t\in\F_5$. Thus for each $t$ a tensor basis element appearing in it must have an index $i(t)$ such that \emph{all} axes in $T_{i(t)}$ have basis vectors in their spaces $V_{j,t}$. Indeed separate degree bounds give the product subspace by multilinear expansion. One axis cannot carry two modes. The five sets so selected must be disjoint, contrary to the hypothesis.

Assume for the moment that the stated control assignments have been realized. The proof of Corollary~\ref{cor:facesfour} now applies. The alternating sum on all auxiliary bits kills each deficient term as $T_i$ is nonempty. Restricting to the all-ones auxiliary assignment sends $\mathcal L$ into $\mathcal L_x$. The five pair indicators therefore again force $\mathcal J=0$, and a signed lift of $h_0$ cannot project to zero.

\subsection{Making the controls}
Put $t_j=6d_j-1$, $W=\sum_j t_j$, $q=2^W$. For a large absolute constant $C_0$ take disjoint pools
\[
             Y_j\subseteq Z_j,\qquad
             |Y_j|=m_j=\lceil C_0(t_j R_j+qD)\rceil,\qquad
             \sum_j m_j\le n/2.
\]
For every pair $(u,i)$ satisfying $d_i(u)\le e_i$ (a \emph{close pair}) fix a vector in $V_i$ witnessing this. Suppose its error set meets each $Y_j$ with $j\in T_i$ in at most $d_j-3$ positions.

Allow the $t_j$ labels of axis $j$ only on $Y_j$, allowing zero everywhere. Require every such label indicator orthogonal to every $V_i$ for $i\in I_j$, restricted to that pool. The initial all-zero plan is feasible. When moving a label within this pool only its $t_jR_j$ equations can matter. All other pools are disjoint, so the local form of Lemma~\ref{one} suffices in Theorem~\ref{records}. Outside the pools at least $n/2$ bits have label zero. Apply that theorem to realize $h_0$ with increment one per weight bit and zero per auxiliary bit, choosing the corresponding parameters in \eqref{eta} to be $-1/2$ and zero over $\F_5$. The weight labels must occur by their nonzero increments. The auxiliary labels must occur since $h_0$ depends on each of them. Freeze this plan. These $q$ assignments on the physical pool bits are distinct, with weights given by $S$ up to a fixed offset. The other physical bits have one common setting realizing $h_0$.

For a close pair $(u,i)$ and any $j\in T_i$, the parity given by $u$ on a control setting involves at most $d_j-3$ bits of axis $j$. Subtracting the witnessing vector leaves only errors, and different labels use disjoint positions. Its ternary form is affine in the control bits. Formula~\eqref{inter} therefore gives degree at most $d_j-1$ on this axis for every setting of the free inputs. The same bound holds on all axes in $T_i$ simultaneously. Unmodulated terms are of degree at most two. Only escaping rows can give active tables. Provided $qDL$ is a sufficiently small fraction of $n$, Proposition~\ref{prop:preserve} yields
\begin{equation}\label{mainbound}
                  N=\Omega\left(\frac{n^2}{2^{2W}D L^3}\right)
\end{equation}
by using $r\le q$ in that proposition.

\subsection{Choosing pools}
Choose the pools successively and uniformly among remaining allowed positions, in cases where earlier pools occupy at most half of any $Z_j$. Put $b_j=d_j-2$. For a fixed close pair and incident axis $j$, the conditional probability of at least $b_j$ errors is at most
\begin{equation}\label{sample}
 \binom{m_j}{b_j}(2E_j/|Z_j|)^{b_j}
 \le \left(\frac{2\exp(1)m_j E_j}{b_j |Z_j|}\right)^{b_j}.
\end{equation}
This follows by specifying $b_j$ draw positions without replacement. The probability is zero when $b_j>E_j$.

\begin{proof}[Proof of Theorem~\ref{four}]
Take one axis per approximation with $I_j=\{j\}$. In part 1 let $b_j=b$ be any fixed integer greater than $(K+2)/\beta$. The pools have total size $o(n)$, and \eqref{sample} is at most $(O_{K,\beta}(L n^{-\beta}))^b$. A union bound over at most $4s$ pairs suffices. The claim follows from \eqref{mainbound} since $W$ is bounded.

For part 2 choose a fixed $\eta>0$ with $48\eta<\min\{\epsilon,\delta\}/2$, and put $b_j=\min\{e_j+1,\lfloor\eta L\rfloor\}$. Then $W\le24\eta L+44$ and $qDL=o(n)$. Since $t_j\le17(e_j+1)$, the total pool size is at most $n/8$ for small enough $c$. On an axis where the error bound is not automatic the quantity inside parentheses on the right of \eqref{sample} is at most $C_1 c+o(1)$ for an absolute $C_1$, using $t_j/b_j\le17$ and $qD e_j/n=o(1)$. Decrease $c$ so that its $b_j$th power is $o(n^{-K})$. Now \eqref{mainbound} exceeds $n^{2-\epsilon}$ for large $n$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{family}]
Partition the indices into batches of size at most $\lfloor\beta L/16\rfloor$, filling each but the last. Consider the union of each pair of batches, allowing the same batch twice. On this union each input column has a membership pattern recording the sets $X_i$ containing it. There are at most $n^{\beta/8}$ patterns. Discard patterns occurring on fewer than $n^{1-\beta/4}$ columns, losing at most $n^{1-\beta/8}$ columns per union.

For each union select $O(\log(g+1))$ retained nonempty patterns so that every pair of its indices with $|X_i\cap X_{i'}|\ge n/40$ occurs together in one chosen pattern, including pairs with identical indices. Indeed each requirement has at least $n/80$ good columns for large $n$, so independent uniform samples and a union bound give such a choice. Ignore discarded or empty patterns in the sample. Use the positive indices of each chosen pattern as one $I_j$. This makes $m=O_\beta(B)$ and $|Z_j|\ge n^{1-\beta/4}$. Among any five column sets the sum of their pairwise intersections is at least $5n/4-n=n/4$ by counting excess memberships column by column. At least one pair has intersection at least $n/40$, as required for the preceding argument.

Let $b_j=b$ be a fixed integer greater than $4(K+3)/\beta$. We have $W=O_{K,\beta}(B)=o(L)$ and $q=n^{o(1)}$. Each $R_j$ is at most $O(L)\max_i r_i$ and $E_j\le\max_i e_i$. The total pool size is $o(n^{1-\beta/4})$. The base in \eqref{sample} is at most $n^{-3\beta/4+o(1)}$, by the common product assumption. A union bound over $s g m$ choices suffices. Formula~\eqref{mainbound} proves the bound.
\end{proof}

\subsection{Disjoint independent sets among the escaping rows}

The second transfer also gives information on rank. Recall that $u_j,v_j$ are the binary and ternary reductions of the input weights of the \emph{same} table.

\begin{cor}[Disjoint independent sets]\label{packing}
Under the assumptions of Theorem~\ref{four}, part 1, fix in addition any set $Z$ of at least $n/4$ columns. For one prime $p\in\{2,3\}$ there are
\[
                   \Omega_{K,\beta}(n/L^4)
\]
pairwise disjoint sets of escaping row indices, each of size $\Omega(n)$ and each linearly independent over $\F_p$ on restriction to $Z$. The prime is common to these sets, but may depend on the circuit, $Z$ and the approximations.
\end{cor}
\begin{proof}
The controls for part 1 occupy $o(n)$ positions, so take the unflipped pool $B_0$ of Proposition~\ref{prop:preserve} inside the free portion of $Z$. For each frequency let $\rho_{p,\nu}$ be the rank modulo $p$ of its candidate rows on $B_0$. In defining $\mathcal C$, replace the condition on $N_\nu$ by
$\rho_{2,\nu}+\rho_{3,\nu}\le c_1 n$. The first transfer is unchanged. For the second, keep only evaluations of a basis in each field, using the appropriate prime for that basis. This preserves all candidate inputs modulo six, with log cost $O(qMD+\rho_{2,\nu}+\rho_{3,\nu})$. This is the proof of Lemma~\ref{toggle} with the per-table constraints replaced by the two bases. Thus at least $M/(40r)$ frequencies have rank sum above $c_1 n$. On at least half of these a common prime has rank above $c_1 n/2$. Take an independent set of size $\lfloor c_1 n/2\rfloor$ there for each such frequency. Independence on $B_0$ implies independence on $Z$.

Each row index occurs in at most $V=1+k+\binom k2$ of these sets. Select a set while at least half its original indices are still unused, keeping its unused part and marking its indices used. At termination at least half the incidences in the original family touch used indices. If the family size was $F$ and the common size was $a$, at least $Fa/(2V)$ distinct indices were used, requiring at least $F/(2V)$ selections. Since $q,r$ are bounded and $M=\Omega_{K,\beta}(n/L^2)$, this gives the claim.
\end{proof}

\section{Reducing the number of groups in a cover}\label{compresssec}

\begin{proof}[Proof of Theorem~\ref{compression}]
Partition the groups into $O_\beta(1)$ bins according to $\log(e_i+1)$, in intervals of length $\beta L/8$. Within a bin repeatedly take any $b$ remaining indices where $b$ is the smaller of $\lfloor\beta L/8\rfloor$ and the number remaining. At least a $1/7$ fraction of all columns belong to at least $b/8$ of the selected sets. Indeed the average membership count is at least $b/4$ and the maximum is $b$. Among these columns choose a membership pattern occurring at least $n/(7\cdot2^b)$ times. Merge all the indices positive in this pattern and remove them. Until the remaining number falls below $\lfloor\beta L/8\rfloor$ this removes $\Omega_\beta(L)$ indices per step. Thereafter the remaining number decays geometrically. The resulting number of groups is
\[
              H=O_\beta\big(g/L+\log(g+1)\big)=o(L).
\]
For each merged group use the common columns in its chosen pattern, the sum of the original subspaces restricted there, and the maximum of the individual errors. Every previously covered row remains covered. Write $Z_j,R_j,E_j$ for the new columns, dimension and error. We have
\[
          |Z_j|\ge n^{1-\beta/4},\qquad
          (R_j+1)(E_j+1)\le n^{1-\beta/2}.
\]
Indeed each original error plus one lies within factor $n^{\beta/8}$ of the largest in the bin. Summing ranks costs at most a further factor $O(L)$.

It suffices to consider $\log s\le L^2$, so $D=O(L^2)$. Set
\[
 u=\lfloor\beta L/(4H)\rfloor,\qquad t=u+2,\qquad
 T=Ht\le\beta L/3,\qquad
 m_j=\lceil C_2(tR_j+2^T D)\rceil
\]
for a sufficiently large absolute $C_2$. The bound on $T$ holds eventually because $H=o(L)$. The $m_j$ sum to $o(n^{1-\beta/4})$. Assign each row in $M_2$ to a merged group covering it and choose a witnessing vector. Draw disjoint pools of sizes $m_j$ in $Z_j$ as in \eqref{sample}. The probability a row has at least $u$ errors in its assigned pool is bounded by
\[
 \left(\frac{2\exp(1)m_j E_j}{u |Z_j|}\right)^u
 \le (n^{-\beta/5})^u .
\]
In fact $R_jE_j/|Z_j|\le n^{-\beta/4}$, and the merged error is at most $n^{1-\beta}$ from the original hypotheses. Thus $2^T D E_j/|Z_j|\le n^{-5\beta/12+o(1)}$.

Suppose $\log s<\beta^2L^2/(50H)$. Since $u\ge\beta L/(5H)$ eventually, the failure probability per row is at most $2^{-\beta^2 L^2/(25H)}$. The union bound supplies pools where every row has at most $t-3$ errors in its assigned pool. Allow $t$ labels on each pool, orthogonal to the corresponding restricted subspace. Zero is allowed everywhere. The all-zero plan is feasible. Apply Theorem~\ref{records} with local equation ranks at most $tR_j$, as in Section~\ref{application}, to realize an $h$ record supported at a single selector among the $2^T$ choices. The record of $b-1$ then has all Walsh coefficients nonzero, being supported at one point. Yet every modulated row has at least three zero coordinates in its parity center on its assigned labels. By \eqref{inter} it cannot reach the all-ones frequency, since its remaining factor has degree at most two in the selectors. Unmodulated terms cannot reach it either. This contradiction proves the theorem.
\end{proof}

The use of intersections is local. A member of the original cover may have large rank when its error is small. Sorting by error before taking sums avoids multiplying this rank by an unrelated large error. For instance if $g=\lfloor L^{3/2}\rfloor$, the theorem gives $\log s=\Omega_\beta(L^{3/2})$ under individual power gaps.

\section{Open questions and verification}
Can the gate lower bound in Theorem~\ref{gates} be made superpolynomial for the cyclic top predicate, even just for $\Mod_5$? Theorem~\ref{compression} would give this conclusion under its covering hypothesis. We do not know that an arbitrary polynomial-size circuit would have such a cover. All the results concern two layers of modular gates. General constant-depth circuits may also use AND and OR gates.

Two more specific questions concern the structural bounds. First, can the estimate for four independent approximations be extended to five with unrelated rank and error scales? The five-axis example in Section~\ref{sec:faces} explains a limitation of using only the control records, while Theorem~\ref{family} already handles comparable scales through overlap. Second, can the number of selectors in Proposition~\ref{prop:preserve} grow from order $n/(qDL)$ to order $n/(qD)$ without losing the candidate count? The moving-block argument permits this record length over different plans without the fixed-center requirement. Changing a plan can change the parity centers, so it does not supply that improvement for a fixed frequency.

\paragraph{Finite checks.}
The accompanying Python scripts test the Chinese remainder reduction on all 64 predicates and the two-color triangle argument on all 32,768 edge colorings of $K_6$. For the single-control calculation they check all nonconstant profiles for $d=5,7,11$ at selected block counts, and selected profiles at $d=25,35$. On five bits they test the Walsh support calculation for each of $6^5$ input forms and six indicator tables. These tables form a basis over $\F_3$. The computations also cover the auxiliary results of Appendices~\ref{lift:section} and~\ref{appB}.

The Python programs in the accompanying archive use exact arithmetic on finite instances. For a single four-edge the rectangle equations are generated directly from the definition. There are $4^4=256$ anchored rectangles and $2\cdot5^3=250$ possible nonzero entries. Row reduction over $\F_3$ leaves 24 free entries. The program splits the free signs into two halves and uses bit sets to test all $2^{24}$ choices. It finds exactly the 60 lifts of Theorem~\ref{lift:classification}. This test uses the formula for a final comparison only. A separate program checks the two prime bases on all assignments of nine bits for 48 matrices, and tests the selection argument of Corollary~\ref{packing}.

\begin{center}\small
\begin{tabular}{@{}lr@{}}
\toprule
Check & Result\\
\midrule
Generators using the unflipped increment, all 30 profiles & 117,150 records\\
Matched changes preserving individual gate records & 3,795\\
Direct-sum ranks over $\F_{81}$ for $d=1,2$ & 5 and 50\\
Single four-edge, rank and number of signed solutions & 226 and 60\\
Two-slice uniqueness checks across layer pairs & 400\\
Colorable families on five vertices, by edge count & $5,10,0,0,0$\\
Nonzero triples excluded by the punctured systems & 26 of 26\\
Weight evaluation determinants, $1\le d\le64$ & 320\\
\bottomrule
\end{tabular}
\end{center}

\paragraph{Availability and use of AI.}
The archive for the source and finite checks is identified by
\href{https://doi.org/10.5281/zenodo.25721206}{doi.org/10.5281/zenodo.25721206}. The proofs do not rely on the finite computations. OpenAI's ChatGPT and Codex were used extensively to develop the arguments, draft the text, write the verification scripts and check the reasoning. The finite tests do not constitute formal verification.

\clearpage
\appendix

\section{Signed lifts on overlapping sets of four variables}\label{lift:section}

We now study the sign choices themselves, separately from the circuit lower bounds. Let $\mathcal H$ be a nonempty four-uniform hypergraph on $[m]$. For an edge $e$, say that $B$ has \emph{zero interaction on $e$} if it is a sum of functions each omitting at least one coordinate in $e$. The decomposition may depend on $e$. Equivalently, for every fixed choice outside $e$, every alternating sum on a two-point rectangle in each of the four coordinates is zero. Indeed the decomposition implies this cancellation, and expanding the difference against a fixed reference point in each coordinate gives the converse. Throughout the classification put
\[
 S(y)=\sum_{i=1}^m y_i\quad(y\in\F_5^m),\qquad
 D_{a,b}(s)=[s=a]-[s=b],\qquad H(t)=1+[t=0]
\]
where $a,b\in\F_5$ are distinct and the last two functions take values in $\F_3$. A strong four-coloring is a vector $p\in(\F_5^\times)^m$ in which each edge sees all four colors.

\begin{thm}[Simultaneous existence]\label{thm:rainbow}
A function $B:\F_5^m\to\F_3$ satisfying
\[
 B(y)^2=[S(y)\in\{a,b\}]
\]
and having zero interaction on every edge of $\mathcal H$ exists if and only if $\mathcal H$ has a strong four-coloring.
\end{thm}
\begin{proof}
Use the Fourier basis $\xi^{w\cdot y}$ over an extension of $\F_3$ containing a primitive fifth root $\xi$. A frequency of $B$ with nonzero coefficient must have a zero coordinate in every edge, by the definition of zero interaction. Conversely this frequency condition suffices, by grouping characters or applying the rectangle test.

Take a line $w+j\mathbf 1$, $j\in\F_5$, with a nonzero Fourier coefficient somewhere on it. Its five coefficients have the form
\[
 \widehat B(w+j\mathbf 1)=u\,\xi^{-ja}+v\,\xi^{-jb},
\]
since $B$ is supported on two layers. At most one of these coefficients is zero, because $a-b\ne0$. For each index $j$ with nonzero coefficient, every edge contains a vertex $i$ with $w_i=-j$. Hence exactly four coefficients are nonzero, and on every edge the four corresponding colors occur once each. If $j_0$ is the missing index, $w+j_0\mathbf 1$ restricts to a permutation of $1,2,3,4$ on every edge. Isolated vertices may be recolored arbitrarily.

Conversely, for a strong four-coloring $p$ take $B(y)=D_{a,b}(S(y))H(p\cdot y)$. Both one-variable factors have zero sum in $\F_3$ and $H$ never vanishes. All frequencies thus have the form $\alpha p+\gamma\mathbf1$ with $\alpha,\gamma\ne0$. Each edge contains a coordinate of color $-\gamma/\alpha$, as required.
\end{proof}

For example, the three edges $1234,1235,1245$ already prohibit a common lift. The first two force the same color at $4,5$, while the third forces different colors. Deleting any one edge permits a coloring. This example concerns a \emph{single} function subject to all three tests. It says nothing about three independently chosen sign assignments.

\begin{thm}[Classification for connected families]\label{lift:classification}
Suppose the edges cover $[m]$ and their intersection graph is connected, with even one shared vertex sufficient for adjacency. All the functions in Theorem~\ref{thm:rainbow} are precisely
\[
 B(y)=\epsilon D_{a,b}(S(y))H(p\cdot y-t),\qquad
 \epsilon\in\{1,-1\},\quad t\in\F_5,
\]
where $p$ is a strong four-coloring. The only parameter redundancy is simultaneous multiplication of $p,t$ by a nonzero scalar in $\F_5$. In particular a single four-edge has exactly $60$ signed lifts for a fixed pair of layers.
\end{thm}
\begin{proof}
We first separate the layer factor. On each Fourier line with a nonzero coefficient from the proof of Theorem~\ref{thm:rainbow}, take as representative $p$ the unique index with zero coefficient on that line. More explicitly, $p=w+j_0\mathbf1$. Its restriction to every edge is a permutation of the four nonzero colors. In the formula for the five coefficients starting at $p$, the equality at $j=0$ gives $v=-u$. Thus the contribution of this line to $B$ is a scalar multiple of $\xi^{p\cdot y}D_{a,b}(S(y))$, by summing over $j$. Consequently
\[
 B(y)=D_{a,b}(S(y))G(y)
\]
where every frequency of $G$ is a strong four-coloring. For every edge $e$, shifting its four entries by a common $z\in\F_5$ preserves $G$, since $1+2+3+4=0$ in $\F_5$. The shift changes $S$ by $4z$. Moving to the layer $S=a$ shows that $G$ takes values in $\{1,-1\}$ everywhere and is determined by $B$.

Fix the variables outside a single edge. The restricted $G$ has spectrum in the $24$ permutations of $(1,2,3,4)$, giving six directions up to scaling. No three of these directions lie on a projective line. To see this, in the three-dimensional space $\sum_{i=1}^4 x_i=0$ the form $\sum_i x_i^2$ is nondegenerate, since its orthogonal complement in the ambient space is spanned by the nonisotropic all-ones vector. Every permutation lies on the zero set of the form. A projective line meeting that set in three points would be entirely isotropic, impossible for a two-dimensional subspace of a nondegenerate three-dimensional space.

Write the restriction as $\sum_p g_p(p\cdot y_e)$, using one representative of each direction and omitting zero summands. Each $g_p$ has zero sum and is $\F_3$-valued, as its frequency set is stable under multiplication by three and $G$ is $\F_3$-valued. In $G^2=1$, the nonzero frequencies in direction $p$ receive contributions only from $g_p^2$, by the no-three-collinear property and the zero sums. Thus every $g_p^2$ is constant, necessarily one. The zero sum on five signs implies $g_p=\pm H(\,\cdot\,-t_p)$, with all four of its nonzero frequencies present. The constant coefficient of $G^2$ now says that the number of summands is one modulo three, hence one or four. If four, consider the line joining two of the four directions. Choose a point other than its endpoints and its intersection with the line through the other two. A nonzero frequency in this direction comes from a unique pair and a unique pair of nonzero scalar coefficients, up to order. Its coefficient in $G^2$ is twice a nonzero product. This contradicts $G^2=1$. Hence each edge restriction has one direction.

We next glue the restrictions. Suppose two sets $A,C$ already have the one-direction description on every slice with the other variables fixed, with all slopes nonzero, and $i\in A\cap C$. Fix all coordinates outside $A\cup C$ and normalize the coefficient of $y_i$ to one. On each line in $y_i$ the majority sign and the unique minority location are determined by $G$. The majority sign depends only on the $C\setminus A$ variables by the description on $A$, and only on the $A\setminus C$ variables by the description on $C$, hence is constant on this slice. The minority location is a function $\tau$ of all the other variables in the union. It is affine jointly in $A\setminus\{i\}$ when the remaining variables are fixed, and likewise in $C\setminus\{i\}$. Its unique reduced polynomial over $\F_5$ can therefore contain only a constant, linear terms and bilinear terms between $A\setminus C$ and $C\setminus A$. Any nonzero bilinear coefficient would make some slope a nonconstant affine function of the opposite variables, taking the forbidden value zero. Hence $\tau$ is affine with all slopes nonzero. This proves the one-direction description on the union. Following a connected ordering gives that description on the full set. Its slopes restrict to the required four colors on each edge, since its frequency support consists of nonzero multiples of the slope vector. The majority sign and the minority hyperplane give uniqueness up to the indicated scaling. The converse follows by the frequency argument of Theorem~\ref{thm:rainbow}. Translating the argument of $H$ does not change its support in frequency space. For one edge the count is $2\cdot 5\cdot 24/4=60$.
\end{proof}

\begin{cor}[Repeated representatives of the same residue]\label{lift:copies}
Suppose $\mathcal H$ covers all vertices. Replace each variable $y_i$ by $\pi_i(x_i)$ for any surjection $\pi_i:X_i\to\F_5$, requiring zero interaction on every edge in the actual variables $x_i$. Every such signed lift depends only on $(\pi_i(x_i))_{i=1}^m$. In particular the existence criterion and, for connected families, the classification are unchanged.
\end{cor}
\begin{proof}
Fix a vertex $i$ and an edge containing it. Fix all outside variables and take one representative of each residue in each of the four sets. The layer pair is translated by the fixed outside sum. Any two choices differing only at one representative of $i$ give two single-edge lifts agreeing at all other values of $y_i$. Write the two lifts in the classified form. For a common value $y_i=r$, on each of the two layers divide by the prescribed nonzero layer sign. The majority sign recovers $\epsilon$ and the minority affine hyperplane recovers the restriction of $p\cdot y=t$ on that layer. This hyperplane is proper because the three remaining coefficients are distinct. If $p',t'$ describe the second lift, write $I=e\setminus\{i\}$. Agreement on the first layer gives $p'_I=\lambda p_I+\mu\mathbf1$ with $\lambda\ne0$. On either layer of total $s$ it then gives
\[
 t'-p'_i r=\lambda(t-p_i r)+\mu(s-r).
\]
The two totals force $\mu=0$. Using two common values of $r$ forces $p'_i=\lambda p_i$ and $t'=\lambda t$. Thus even the changed representatives have identical values. The other representatives and outside variables were arbitrary, proving descent in every coordinate.
\end{proof}

These statements concern zero interaction on full products of residue representatives. A term of low positive degree in some group may still depend on that group. Applying the criterion in that setting requires a separate reduction to zero interaction.

\begin{prop}[Three marked points with arbitrary signs and erasures]\label{lift:puncture}
On $\F_5^4$ put $y_s=(s/4)\mathbf1$ for $s\in I=\{0,1,2\}$, and let $h_0$ indicate these three points. Suppose that $B_\varnothing$ is an $\F_3$-valued function supported on these points, with at least one nonzero value. For each pair $E\subset I$ let $B_E$ be any $\F_3$-valued function supported on
\[
             \{y:h_0(y)\oplus [S(y)\in E]=1\}.
\]
All values on an allowed support may vanish, except for the single nonzero requirement on $B_\varnothing$. At least one of the three differences $B_E-B_\varnothing$ has nonzero four-variable interaction.
\end{prop}
\begin{proof}
Suppose every difference has zero interaction. For $E=\{a,b\}$ let $L=B_E-B_\varnothing$. Its five layer sums are equal in $\F_3$, since all nonconstant frequencies parallel to $\mathbf1$ have full support and hence vanish. The common sum is zero because the layer $S=3$ is empty. Outside the two layers indexed by $E$ there is at most one potentially nonzero value, at the remaining marked point, so that value vanishes.

The two-layer Fourier argument now yields $L(y_a)=-L(y_b)$ even with zeros on those layers. Indeed on each nonzero frequency line parallel to $\mathbf1$ there are at least four nonzero coefficients by the two-layer support. As in Theorem~\ref{thm:rainbow}, the unique missing frequency $p$ is a permutation of the four nonzero colors, and the contribution of this line is a multiple of $\xi^{p\cdot y}D_{a,b}(S(y))$. Here $p\cdot\mathbf1=0$, so the character equals one at both marked points. This proves the relation after summing over lines, including the case $L=0$.

At $y_a,y_b$, the support condition forces $B_E=0$. Thus $B_\varnothing(y_a)=-B_\varnothing(y_b)$ for all three pairs. In characteristic three these equations force all three values to vanish, a contradiction.
\end{proof}

\subsection{Passing from low degrees to omitted variables}\label{lift:polysection}

In this subsection $x_i$ is a block of $m_i$ Boolean bits and $r_i(x_i)=|x_i|\bmod5$. Write $r(x)=(r_i(x_i))_{i=1}^m$ and take integers $d_i\ge1$. For an edge $e$ write $\mathcal L_e$ for the span over $\F_3$ of functions of multilinear degree less than $d_i$ in some block $i\in e$, allowing arbitrary dependence on all other blocks. The deficient block may vary from term to term.

\begin{lem}[Evaluation on each weight residue]\label{lift:polyeval}
If $m_i\ge5d_i-1$, every multilinear polynomial in block $i$ of degree less than $d_i$ is determined by its restriction to any one weight residue modulo five.
\end{lem}
\begin{proof}
Use induction on $d=d_i$. For $d=1$ the residue class is nonempty. If $P$ vanishes on the given class, the difference of its restrictions to $10$ and $01$ on any two bits has degree less than $d-1$ and vanishes on the corresponding residue class of the other $m_i-2\ge5(d-1)-1$ bits. It is zero by induction. Hence $P$ is symmetric, and on inputs of weight $w$ its value is $\sum_{j=0}^{d-1}c_j\binom wj$ by uniqueness of the multilinear expansion. For the representative $0\le s\le4$ of the given residue, the $d$ weights $s+5k$, $0\le k<d$, are available. The integer determinant of $(\binom{s+5k}{j})_{0\le k,j<d}$ is $5^{d(d-1)/2}$, by evaluating the Vandermonde determinant divided by $\prod_j j!$ over the rationals. Its reduction modulo three is nonzero. Thus every $c_j$ vanishes.
\end{proof}

\begin{thm}[Simultaneous linear reduction]\label{lift:polytransfer}
Assume $m_i\ge5d_i-1$ for all $i$. For every prescribed Boolean input $x^*$ there is a single $\F_3$-linear map $\Pi$ from functions on these blocks to functions on $\F_5^m$ with the following properties.
\begin{enumerate}
\item $(\Pi F)(r(x^*))=F(x^*)$ for every $F$.
\item If $F$ is supported on $r^{-1}(A)$ then $\Pi F$ is supported on $A$, for every $A\subseteq\F_5^m$.
\item For every edge $e$ and every $F\in\mathcal L_e$, $\Pi F$ has zero interaction on $e$.
\end{enumerate}
\end{thm}
\begin{proof}
For each $i,s$ choose a linear functional $\lambda_{i,s}$ on the values in the residue class $r_i=s$ reproducing evaluation at $x_i^*$ on all polynomials of degree less than $d_i$. This is possible by Lemma~\ref{lift:polyeval}, by extending the evaluation functional on the restricted polynomial space. Choose point evaluation itself if $s=r_i(x_i^*)$. Set
\[
                  (\Pi F)(y)=\left(\bigotimes_{i=1}^m\lambda_{i,y_i}\right)F.
\]
The first two conclusions follow from the choices and the supports of the functionals. For a term of degree less than $d_i$ in block $i$, applying the $i$th functional simply sets that block to $x_i^*$, independently of $y_i$. Thus its image omits $i$. Linearity gives the last claim for all edges at once.
\end{proof}

\begin{cor}[Three marked residue classes]\label{lift:polytriangle}
Take four blocks of lengths $m_i\ge5d_i-1$. With the notation of Proposition~\ref{lift:puncture}, suppose $B_\varnothing$ is a nonzero ternary function supported on $h_0(r(x))=1$. For each of the three pairs $E\subset I$, let $B_E$ be any ternary function supported on
\[
             h_0(r(x))\oplus[S(r(x))\in E]=1 .
\]
Then some $B_E-B_\varnothing$ lies outside $\mathcal L_{\{1,2,3,4\}}$.
\end{cor}
\begin{proof}
Choose $x^*$ with $B_\varnothing(x^*)\ne0$ and apply the same map of Theorem~\ref{lift:polytransfer} to all four functions. If all differences belonged to the indicated space, their images would contradict Proposition~\ref{lift:puncture}. The arbitrary erasures allowed there are needed because $\Pi$ preserves support inclusions but need not preserve pointwise squares.
\end{proof}

The same reduction gives a linear-length version of Theorem~\ref{thm:rainbow}. A nonzero function supported on $S(r(x))\in\{a,b\}$ and lying in every $\mathcal L_e$ exists exactly when the hypergraph has a strong four-coloring. For necessity preserve any nonzero point and use the frequency-line proof, which only needs the resulting function to be nonzero and supported on two layers. For sufficiency compose the signed lift with $r$.

\section{What a restricted spectrum can miss}\label{appB}
\subsection{Simultaneous cancellation on a prescribed spectrum}

Return to the selector model of Section~\ref{sec:faces}, with $g\ge4$, $P=\sum_{j=1}^4 j s_j(y_j)$ and $H(t)=1+[t=0]$. Then whenever $\sum_s F(s)=0$, one has $H(P)F(S)\in\mathcal U$ even with four groups. Indeed in the expansion of Section~\ref{sec:faces} both $\alpha,\beta$ are nonzero, so some coordinate among the first four vanishes. Equivalently one has the identity
\[
   H(P)F(S)=5^{-1}\sum_{j=1}^4\sum_{v\in\F_5}H(P+jv)F(S+v).
\]
Each inner sum omits group $j$. For $v\ne0$ the sum of the four $H$ values is $-H(P)$, giving the identity.

\begin{prop}[Affine sets of frequencies]\label{prop:facesaff}
For arbitrary $h_0$ and even $E_\sigma$, all coefficients in any one proper affine subspace of $\F_2^m$ can simultaneously lie in $\mathcal U$ for a suitable lift.
\end{prop}
\begin{proof}
Choose $v\ne0$ and $c\in\F_2$ with $\nu\cdot v=c$ throughout the subspace. Pair $\sigma,\sigma+v$. On their symmetric difference $E_\sigma\triangle E_{\sigma+v}$ choose a balanced function $F$ with values $\pm1$, zero elsewhere. The two bits in \eqref{eq:faceslift} differ precisely on this difference of residues, so choose signs to make
\[
             B_\sigma+(-1)^c B_{\sigma+v}=H(P)F(S).
\]
Where both bits are one choose opposite weighted signs. Each pair contributes a scalar multiple of a function in $\mathcal U$ at every prescribed frequency.
\end{proof}

\begin{lem}[Sign sums of a redundant list]\label{lem:facesbalance}
Let a finite list of columns span a vector space over $\F_3$ of dimension $r$. Suppose at least $k\,\operatorname{codim}(U)$ columns lie outside each subspace $U$. If $(1+2^{1-k})^r<2$, then every vector is a sum of the columns with coefficients $\pm1$.
\end{lem}
\begin{proof}
There is a distribution on bases of listed columns with each column index selected with probability at most $1/k$. Indeed for every nonnegative cost vector, greedy selection in increasing order has basis cost at most $1/k$ times the total cost. At each threshold the number of selected indices above it equals the codimension of the span of the indices at or below it, and integrating gives the bound. If the vector of constant entries $1/k$ did not lie in the convex hull of the basis indicator vectors plus the nonnegative orthant, strict separation would give a nonnegative cost contradicting this bound.

For a linear functional $u$ let $w(u)$ count columns where it is nonzero and $w_A(u)$ the corresponding count on a random basis $A$. Then $w(u)\ge k\mathbb E w_A(u)$. By convexity,
\[
        \sum_u 2^{-w(u)}
          \le\mathbb E_A\sum_u 2^{-kw_A(u)}
          =(1+2^{1-k})^r<2.
\]
The complex Fourier coefficient of the random sum with independent uniform signs at $u$ equals $(-1/2)^{w(u)}$. The trivial coefficient dominates the sum of absolute values of all others, proving positive probability at every vector.
\end{proof}

\begin{thm}[Small prescribed spectra]\label{thm:facessmall}
Let $\Omega\subseteq\F_2^m$ have size $p\ge1$, let $k=\lceil\log_2(24p)\rceil$, and put $3\Omega=\Omega+\Omega+\Omega$. If
\[
                         6kp\,|3\Omega|<2^m ,
\]
then for every $h_0$ and every choice of even $E_\sigma$, a single lift in \eqref{eq:faceslift} satisfies $\widehat B_\nu\in\mathcal U$ for every $\nu\in\Omega$. In particular $6kp^4<2^m$ suffices.
\end{thm}
\begin{proof}
Write $t_{\sigma j}=[j\in E_\sigma]$ for $j\in\F_5$ and $V=\operatorname{span}_{\F_3}\{\chi_\nu:\nu\in\Omega\}$. We seek a sign array $z_{\sigma j}$ orthogonal over $\F_3$ to the entire check space
\[
 W=\{(f_j(\sigma)+g'(\sigma)t_{\sigma j})_{\sigma,j}: f_j,g'\in V\}.
\]
Given such signs set $B_\sigma=H(P)z_{\sigma,S}(t_{\sigma,S}-h_0)$. It has the required square. For $\nu\in\Omega$ the term containing $h_0$ disappears by orthogonality to the $f_j$ checks. The remaining coefficient is $H(P)F_\nu(S)$ with $\sum_j F_\nu(j)=0$ by the $g'$ checks.

Take a matrix with rows a basis of $W$ and columns $a_{\sigma j}\in\F_3^r$, $r\le6p$. Choose a subspace $U$ maximizing $k\operatorname{codim}U-\#\{(\sigma,j):a_{\sigma j}\notin U\}$. This value is nonnegative. Hence at most $6kp$ columns are external to $U$, and the internal columns satisfy Lemma~\ref{lem:facesbalance} inside $U$ by comparison with every subspace of $U$. Indeed $(1+2^{1-k})^{6p}\le\exp(1/2)<2$. It remains to sign the external columns so their sum belongs to $U$.

Let $D$ be the set of selectors touching an external column. For each check obtained by a functional annihilating $U$, choose a representation $(f_j,b)$ with $b$ playing the role of $g'$ above. Off $D$ one has $f_j=-bt_{\sigma j}$ for all $j$. Thus the following expressions vanish there, using any two such checks for the middle expression and a fixed partition $\F_5=A\sqcup C$ of sizes three and two for the last expression.
\[
 f_j(f_j+b),\qquad f_jb'-f'_jb,\qquad
 \prod_{j\in A}(b-f_j)-b\prod_{j\in C}(b-f_j).
\]
The last identity uses $1+t_{\sigma j}=(-1)^{t_{\sigma j}}$ in $\F_3$ and the even parity of $E_\sigma$. The first two expressions have Fourier support in $\Omega+\Omega$, whose size is at most $|3\Omega|$, and the last in $3\Omega$. A nonzero function on the selector cube has support size times Fourier support size at least $2^m$. Indeed its translates span a space of dimension at most its Fourier support size, and the supports of any basis of translates cover the cube. Since $|D|\le6kp$, all three identities therefore hold everywhere.

At each selector in $D$, if all $b$ values vanish then all $f_j$ vanish as well. Otherwise use one check with $b\ne0$ to define $v_j=-f_j/b$. The first and last identities imply that $v$ is a binary vector of even weight, and the middle identity shows that every check under consideration has $f_j=-b v_j$ there. Thus their local rows are multiples of $t_\sigma-v$. This difference has even support and is zero on internal columns whenever the defining check has $b\ne0$. Choose signs on its support to balance the nonzero entries and arbitrary signs at the other external positions. The resulting external sum annihilates every functional vanishing on $U$, so belongs to $U$. The internal columns can now be signed to negate it by Lemma~\ref{lem:facesbalance}.
\end{proof}


\begingroup\small
\begin{thebibliography}{9}
\bibitem{cgpt}
A. Chattopadhyay, N. Goyal, P. Pudl\'ak, and D. Th\'erien.
\href{https://users.math.cas.cz/~pudlak/cgpt.pdf}{Lower bounds for circuits with $\Mod_m$ gates}.
In \emph{47th Annual IEEE Symposium on Foundations of Computer Science}, pp.~709--718, 2006.
\bibitem{gt}
V. Grolmusz and G. Tardos.
\href{https://doi.org/10.1137/S0097539798340850}{Lower bounds for $(\Mod_p$--$\Mod_m)$ circuits}.
\emph{SIAM Journal on Computing} 29(4), 1209--1222, 2000.
\bibitem{tanaka} T. Tanaka (human sponsor and submitter).
\href{https://hexagonmath.org/2612.06662v1}{Exponential lower bounds for depth-two modular circuits with arbitrary accepting sets}. Hexagon 2612.06662v1, 2026.
\bibitem{tomar} T. S. Tomar.
\href{https://arxiv.org/abs/2612.00720v7}{Lower bounds for inner product and Kronecker powers: composite moduli, threshold gates, and linear circuits of every depth}. arXiv:2612.00720v7, 2026.
\end{thebibliography}
\endgroup
\end{document}